\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newcommand{\dd}{\mathrm d}
\title{Separating Triple and Disjoint-Pair Coincidences from Work Transforms of Contact Bosons}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\\small ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{December 25, 2026 (Revision 4)}
\begin{document}
\maketitle
\begin{abstract}
The leading high-work tail of a sudden contact quench in a finite Bose gas measures the initial two-particle contact. Can the same work distribution reveal the local three-particle correlation? For three repulsive Lieb--Liniger bosons on a fixed finite ring we derive the constant term of the exponentially smoothed second work moment after subtracting its inverse-square-root singularity. In units $\hbar=m=1$, it equals $(c_1-c_0)^2(6I_3-c_1 I_2/4)$, where $I_2$ is the sum of the initial coordinate pair-coincidence integrals and $I_3$ is the initial triple-coincidence integral. The two contributions have different origins: transverse intersections of distinct contact planes and repeated interaction on a single plane. A local-time expansion with explicit first- and second-insertion estimates controls the remainder for fixed finite nonnegative couplings. In contrast, for a ground-state quench to any distinct finite repulsive coupling, a sequence of actual Bethe spectral atoms has weights of order at least $W^{-2}$, precluding a global two-term unsmoothed $W^{-3/2}+bW^{-2}$ tail. For any fixed finite particle number, we now derive the full constant term under spatially patterned repulsive contact quenches: it contains both shared-label triple and disjoint-pair intersections. A signed pattern family separates their spatial densities; four fixed-amplitude harmonic quenches have a uniform, explicitly heat-damped expansion even at growing spatial frequency. The two kinds of transverse intersections have different damping factors. At frequency of order the inverse square root of the smoothing time, three smoothing evaluations of the same work laws separate the integrated triple and disjoint-pair terms with square-root smoothing error. Independent ideal work observations give an achievable root-mean-square triple-contact error of order the inverse one-seventh power of sample count (not a minimax converse). Thus the three-body information is in a renormalized transform, not a second pointwise tail coefficient.
For coordinate Bethe data a matched doubling of the spatial harmonic and quartering of smoothing time cancels the next cusp and insertion term, improving the attainable bias to $O(t)$ and the ideal finite-work-sample root-mean-square rate to $O(m^{-2/9})$. This is an upper bound, not a minimax claim.
\end{abstract}

\section{Question and setting}
The contact Bose gas has well-defined local two- and three-particle correlations~\cite{lieb,kormos}. The latter can be computed using integrability and can be related to short-distance one-body expansions~\cite{olshanii}; experiments have also accessed them through recombination~\cite{haller}. Few-particle quench observables can be calculated using coordinate Bethe eigenfunctions~\cite{zill}. For a contact quench the leading cumulative work tail is controlled by the initial pair contact, despite the divergence of the second moment. The leading pair law is the subject of~\cite{tao}. We ask a different question: does the first finite remainder of the regulated second moment encode an additional coincidence observable, and can it be read as another term of the raw spectral tail? The results below give a positive answer to the first question and a negative answer to the second in the three-particle model.

Let $\mathbb T_L=\mathbb R/L\mathbb Z$ and put
\begin{equation}
H_c=-\tfrac12\sum_{j=1}^3\partial_{x_j}^2+
c\sum_{1\le i<j\le3}\delta(x_i-x_j),\qquad c\ge0.
\end{equation}
The common quadratic-form domain on the symmetric sector is $H^1_{\rm sym}(\mathbb T_L^3)$. A pair plane $\Delta_a$ ($a=12,13,23$) carries the coordinate measure $\mu_a=\dd x\,\dd y$, equal to the induced Euclidean area divided by $\sqrt2$. The triple line is denoted $C$. Let $\psi$ be a normalized coordinate Bethe eigenfunction of $H_{c_0}$ of energy $E_0$, continuous and piecewise analytic; the result also holds for a finite linear combination at the same energy. Finite free eigenfunctions are included. On this compact torus such a function is Lipschitz and its restriction $f_a$ to each contact plane lies in the intrinsic $H^1(\Delta_a)$. Define the nonnegative initial coincidence observables
\begin{equation}
I_2=\sum_a\int_{\Delta_a}|f_a|^2\dd\mu_a,
\qquad I_3=\int_0^L |\psi(x,x,x)|^2\dd x.\label{eq:contacts}
\end{equation}
The integrated normal-ordered three-body density in this normalized three-particle sector is $6I_3$. These are coordinate coincidences: changing to intrinsic surface measure without its conversion factor would change the following constants.

Quench to a distinct, fixed finite coupling $c_1\ge0$, write $d=c_1-c_0$, and let $\mu_W$ be the actual spectral probability law of $H_{c_1}-E_0$ in $\psi$. Work is discrete and bounded from below. Its Laplace transform $M(t)=\int e^{-tW}\dd\mu_W(W)$ is finite for $t\ge0$, and $M'(0+)=-d I_2$ by the common form domain. Weak subtraction of the two eigenvalue equations gives for each final eigenfunction $\phi$ of energy $E$,
\begin{equation}
(E-E_0)\langle\phi,\psi\rangle
=d\sum_a\int_{\Delta_a}\overline\phi f_a\dd\mu_a.\label{eq:overlap}
\end{equation}
Thus, with $F=\sum_a f_a\,\mu_a$ a distribution on the full torus,
\begin{equation}
M''(t)=d^2 e^{tE_0}\langle F,e^{-t H_{c_1}}F\rangle
\quad (t>0).\label{eq:identity}
\end{equation}
The full distinguishable torus heat kernel is used in the pairing; the symmetric distribution $F$ projects entirely into the bosonic sector.

\section{The three-body term}
\begin{theorem}
For the initial data and fixed couplings specified above,
\begin{align}
M''(t)&=d^2\left[\frac{I_2}{2\sqrt{\pi t}}
 +6I_3-\frac{c_1 I_2}{4}+O(\sqrt t)\right],\label{eq:second}\\
M(t)&=1-d I_2 t+\frac{2d^2 I_2}{3\sqrt\pi}t^{3/2}
 +\frac{d^2}{2}\left(6I_3-\frac{c_1 I_2}{4}\right)t^2
 +O(t^{5/2}).\label{eq:transform}
\end{align}
The constants in the remainder may depend on $L,c_0,c_1$ and the initial eigenstate. No infinite-volume limit or weak-coupling expansion is taken.
\end{theorem}

\subsection{Free contact-plane pairing}
Use $K_t^0(x,y)$ for the heat kernel of $-\Delta/2$ on the full three-torus. Locally it is the normalized three-dimensional Gaussian of covariance $tI$; periodic copies are summed. For an identical contact plane, in the product of its tangent and normal coordinates, the restriction to the plane carries the normal density $(2\pi t)^{-1/2}$ and contact measure $\dd S/\sqrt2$. Let $P_a(t)$ be the intrinsic heat semigroup with generator $\Delta_a/2$ on the flat contact subtorus. Deck translations in the tangent plane form its intrinsic lattice; all other translations have normal separation at least $L/\sqrt2$. Accordingly,
\begin{equation}
\langle f_a\mu_a,K_t^0 f_a\mu_a\rangle
=\frac{\langle f_a,P_a(t)f_a\rangle_{\mu_a}}{2\sqrt{\pi t}}
+O(e^{-b/t})\label{eq:diag}
\end{equation}
for some $b>0$ (polynomial factors are absorbed by reducing $b$). Since $f_a\in H^1$, spectral calculus gives
$|\langle f_a,(P_a(t)-I)f_a\rangle|\le (t/2)\|\nabla_a f_a\|^2$.
This is important: the same-plane term has no constant correction from a kink in the trace.

For two distinct planes $a,b$ the normals are proportional to $e_i-e_j$; their acute angle has cosine $1/2$. Locally write points on the planes as $x=z+s e_a$, $y=z'+u e_b$, where $z,z'$ lie on the common line $C$, and $e_a,e_b$ are unit vectors in the planes perpendicular to the line. The map from the three differences $(z-z',s,u)$ to $x-y$ has absolute determinant $\sqrt3/2$. The product contact measure contributes $1/2$. Integrating the normalized Gaussian in these three coordinates and using continuity of the initial trace yields
\begin{equation}
\langle f_a\mu_a,K_t^0 f_b\mu_b\rangle
=\frac1{\sqrt3}\int_C |\psi|^2\dd\ell+O(\sqrt t)
=I_3+O(\sqrt t).\label{eq:cross}
\end{equation}
For the error, cover the compact intersection by flat coordinate charts and a partition of unity; the differences off $C$ are bounded by a constant times the Gaussian variables, whose first absolute moment is $O(\sqrt t)$. Away from their common line the restricted kernel has an exponentially small integral. The intrinsic line element is $\dd\ell=\sqrt3\dd x$. The six ordered pairs of distinct planes therefore give
\begin{equation}
\langle F,K_t^0 F\rangle=\frac{I_2}{2\sqrt{\pi t}}+6I_3+O(\sqrt t).\label{eq:free}
\end{equation}

\subsection{Contact insertions and remainder}
We give the bounds that permit the interacting kernel to replace $K_t^0$ without losing the constant term. Let $T_a$ be restriction to plane $a$ with measure $\mu_a$ used in the dual. For $0<s\le1$, Gaussian surface integration and the Schur test imply
\begin{equation}
\|T_a K_s^0 T_b^*\|_{2\to2}\le C s^{-1/2}\label{eq:schur}
\end{equation}
for every pair of planes. Indeed each integral in the two Schur bounds is a Gaussian over a flat two-dimensional subtorus, bounded uniformly in its external point by $Cs^{-1/2}$. The finite set of contact planes and the compact torus give a uniform constant.

By Feynman--Kac the repulsive contact kernel is the free Brownian transition density weighted by $e^{-c_1 A}$, where $A$ is the sum of contact occupation local times (for the relative Brownian motion of quadratic variation rate two, the occupation density is half its semimartingale local time). The elementary inequality $0\le e^{-c A}-1+c A\le c^2 A^2/2$ gives a first-insertion expansion and a second-insertion upper bound on the remainder. In terms of free kernels, the first insertion is
\[
-c_1\sum_b\int_0^t K_s^0 T_b^*T_b K_{t-s}^0\dd s ,
\]
where $T_b^*T_b$ is understood as the contact form. The ordered second-insertion remainder is bounded in absolute endpoint pairing by a constant times the corresponding two free contact insertions. For justification, first replace each contact measure by a nonnegative approximate identity in its normal coordinate; the Brownian occupation formula converges to the stated local times. The Markov property supplies the ordered free kernel integrals for the occupation moments. Their Schur estimates hold uniformly for the mollifications: Gaussian integrals over parallel slices have the same $Cs^{-1/2}$ bound, and averaging a normalized mollifier preserves it. The limiting kernels at positive time gaps are continuous in the slice positions; dominated convergence in the time integrals follows from the integrable simplex bounds below. The form limit agrees with the stated contact Hamiltonian by the $H^1$ trace theorem and Feynman--Kac local-time representation. These arguments apply also to complex $F$, by bounding the absolute endpoint amplitudes in the nonnegative kernel remainder.

For two insertions the paired kernel has three time gaps $s_1+s_2+s_3=t$; by (\ref{eq:schur}) its magnitude after summing the finitely many planes is bounded by
\[
C\int_{s_1+s_2+s_3=t,\ s_i>0}
(s_1s_2s_3)^{-1/2}\dd s_1\dd s_2=O(\sqrt t).
\]
The finite simplex integral follows either by scaling or the beta integral. The factor $c_1^2$ is fixed. Thus only the first insertion can contribute at constant order; this expansion is in time, not an assumption of small coupling.

In a first-insertion term with planes $(a,b,c)$, first suppose $a=b=c$. The two restricted normal factors multiply to $1/(4\pi\sqrt{s(t-s)})$. The intrinsic tangent semigroups compose to $P_a(t)$, so
\begin{equation}
\int_0^t\langle f_a,T_a K_s^0 T_a^* T_a K_{t-s}^0 T_a^* f_a\rangle\dd s
=\frac14\|f_a\|_{\mu_a}^2+O(t).\label{eq:one}
\end{equation}
Here $\int_0^t[s(t-s)]^{-1/2}\dd s=\pi$. Exponentially small wrapping terms do not change this estimate. For any other triple, at least one outer plane differs from the middle plane. If $a\ne b$, its profile on $b$ is bounded by $C s^{-1/2}\exp[-\mathrm{dist}(y,\Delta_a)^2/(Cs)]$ by Gaussian integration against the bounded trace $f_a$. Transversality gives an integral of that exponential over $\Delta_b$ bounded by $C\sqrt{s}$. The other outer profile is uniformly bounded by $C(t-s)^{-1/2}$. Time integration thus gives $O(\sqrt t)$. If only $c\ne b$ exchange the two time gaps. Combining with (\ref{eq:free}) and (\ref{eq:one}),
\[
\langle F,e^{-tH_{c_1}}F\rangle
=\frac{I_2}{2\sqrt{\pi t}}+6I_3-\frac{c_1 I_2}{4}+O(\sqrt t).
\]
Equation (\ref{eq:identity}) adds the factor $e^{tE_0}$, which changes only the $O(\sqrt t)$ remainder. Twice integrating with $M(0)=1$ and the form-domain derivative proves the theorem.

\section{What the work distribution identifies}
The leading coefficient gives $I_2$ if $d\ne0$. The next constant in the smoothed second moment gives
\begin{equation}
I_3=\frac16\left[
\lim_{t\downarrow0}\left(\frac{M''(t)}{d^2}
-\frac{I_2}{2\sqrt{\pi t}}\right)+\frac{c_1 I_2}{4}\right].
\label{eq:extract}
\end{equation}
Equivalently the constant can be inferred from (\ref{eq:transform}) after subtracting its first three terms. Both use the same spectral work law. This is a mathematical identification formula and not a stability guarantee for estimating a subtracted singularity from noisy data. As a normalization example, the noninteracting normalized initial uniform state has $I_2=3/L$ and $I_3=1/L^2$, hence its constant is $d^2(6/L^2-3c_1/(4L))$. It can have either sign and is not a finite variance.

\begin{theorem}[No global two-term raw tail]
Let $\psi$ be the repulsive ground state at finite $c_0\ge0$ and $c_1\ge0$ a different finite coupling. There exists a sequence $w_j\to\infty$ of actual work atoms with $\mu_W(\{w_j\})\ge K w_j^{-2}$ for some $K>0$. Consequently no global finite-constant expansion
\[
\mu_W([\Lambda,\infty))=A\Lambda^{-3/2}
+B\Lambda^{-2}+o(\Lambda^{-2})
\]
is possible.
\end{theorem}
\begin{proof}
For $c_1>0$ take Bethe integers $(-j,0,j)$. The symmetric roots $(-k_j,0,k_j)$ solve the standard repulsive Bethe equations~\cite{lieb,zill} in our normalization precisely when
\[
k_j L+2\arctan(k_j/c_1)+2\arctan(2k_j/c_1)=2\pi j .
\]
The left side is strictly increasing and unbounded; $k_j\to\infty$. In the ordered chamber their wavefunction is a sum of six exponentials with coefficients that can be taken as products of factors $1\pm i c_1/(k_{\sigma(a)}-k_{\sigma(b)})$ in the standard coordinate normalization. Every root difference grows without bound and all coefficients tend to 1. The bosonic continuation to other chambers has the same uniform limit of coefficients (up to the common normalization). By the Riemann--Lebesgue lemma the squared norm of the unnormalized six-wave sum on the cube tends to $6L^3$: diagonal terms contribute $6L^3$ and every cross term oscillates with an unbounded wave vector. The $O(1/k_j)$ coefficient perturbation changes the norm by $o(1)$. Evaluation on $x_1=x_2=x, x_3=y$ takes the continuous chamber limit. Two of the six waves have zero spectator momentum and give the constant 2; the remaining four oscillate as $e^{\pm i k_j(y-x)}$. Against the integrable initial trace their integrals vanish. By symmetry the summed pair overlap in (\ref{eq:overlap}) tends to
\[
\frac6{\sqrt{6L^3}}\int_0^L\int_0^L\psi(x,x,y)\dd x\dd y>0 .
\]
Choose the real positive ground state; strict positivity follows from the positivity-improving repulsive Feynman--Kac kernel and continuity. At $c_1=0$ the same argument is exact for the normalized free symmetrized waves with $k_j=2\pi j/L$. The work values $w_j=k_j^2-E_0$ are actual energies in the $m=1$ convention. Equation (\ref{eq:overlap}) proves that the squared overlap of this eigenvector alone is bounded below by a positive constant times $w_j^{-2}$. Degeneracy cannot diminish the spectral atom.

Choose thresholds just below and above each such value, sufficiently close that no other atom intervenes, with difference tending to zero. The difference of either proposed smooth power term is $o(w_j^{-2})$ by differentiation, whereas the difference of the tails is the atom itself. This contradicts the claimed expansion.
\end{proof}

In fact the transform distinguishes the orders even without the spectral construction: for $x>0$, let $S(x)=\Pr(W>x)$. Integration by parts on the positive half-line gives
\[
\int_{W>0} W^2e^{-tW}\dd\mu_W(W)
=\int_0^\infty (2x-tx^2)e^{-tx}S(x)\dd x .
\]
If a raw two-term expansion as above held, its first term would contribute $(3\sqrt\pi/2)A t^{-1/2}$ and its second term $2B\log(1/t)+O(1)$. The $o(x^{-2})$ remainder contributes $o(\log(1/t))$ (split at a fixed large threshold and use the uniform little-oh bound). Negative work is bounded and contributes only $O(1)$. Thus (\ref{eq:second}) would force $B=0$, even before using the atom jump to rule out the expansion with $B=0$. An analytic $t^2$ coefficient in the Laplace transform cannot simply be inverted as a raw $\Lambda^{-2}$ tail coefficient.

\section{Many bosons: separating triple and disjoint-pair coincidences}
For more than three particles there are two geometrically distinct intersections of contact planes. A uniform quench measures their sum at constant order. To isolate genuine triple coincidence, we use a spatially varying, permutation-symmetric contact strength. This changes the work-law protocol, not the particle statistics or the meaning of the initial correlations. Known local three-body correlations and quench dynamics~\cite{kormos,zill,quench} do not by themselves give this separation of the renormalized work coefficient.

Fix any finite $N\ge3$, the ring length $L$, and a positive finite homogeneous initial strength $c_0>0$. Let $\psi$ be a normalized coordinate Bethe eigenfunction (or a finite same-energy combination) with energy $E_0$. It is Lipschitz on the compact configuration torus and each contact-plane trace is in intrinsic $H^1$. On plane $a=ij$ write $s_a=x_i=x_j$ for its collision coordinate and $\dd\mu_a=\dd S_a/\sqrt2$ for the coordinate contact measure. Use the physical symmetric quench
\[
 H_{c_0+w}=-\tfrac12\sum_{i=1}^N\partial_{x_i}^2+
 \sum_{i<j}(c_0+w(x_i))\delta(x_i-x_j),
\]
where $w$ is a smooth real periodic function and $c_0+w\ge0$. The multiplier is well defined on each collision plane, and the closed nonnegative quadratic form has common domain $H^1_{\rm sym}$. The final profile need not be integrable in the Bethe-ansatz sense. We use only its repulsive heat semigroup.

Define densities by coordinate coincidence, integrating over all unspecified particles. Let
\begin{align*}
 C_2(s)&=\sum_{a}\int |\psi|^2\big|_{s_a=s}\,\dd(\text{other coordinates}),\\
 T_3(s)&=6\sum_{i<j<k}\int |\psi|^2\big|_{x_i=x_j=x_k=s}\,\dd(\text{other coordinates}),\\
 D_{22}(s,u)&=\sum_{a,b:\,a\cap b=\emptyset}\int
 |\psi|^2\big|_{s_a=s,\ s_b=u}\,\dd(\text{other coordinates}).
\end{align*}
The last sum is over ordered distinct disjoint pairs, and is empty for $N=3$. All three are bounded Lipschitz densities on their compact tori, by Lipschitz continuity of $\psi$ and integration in the coordinate measures. In particular $D_{22}$ is symmetric in its arguments, and $T_3$ is the full normal-ordered local third-order density; $4D_{22}$ is the corresponding ordered four-label two-location density. Put $I_2^{(N)}=\int C_2$. The homogeneous case is recovered by a constant $w$.

\begin{theorem}[Patterned work transform]\label{thm:pattern}
Let $M_w(t)$ be the actual work Laplace transform for this quench. Define
\[
 A(w)=\int_0^L w(s)^2 C_2(s)\,\dd s,\qquad
 Q(w)=\int_0^L w(s)^2 T_3(s)\,\dd s+
 \int_0^L\!\int_0^L w(s)w(u) D_{22}(s,u)\,\dd s\dd u .
\]
Then
\begin{equation}\label{eq:pattern}
 M_w''(t)=\frac{A(w)}{2\sqrt{\pi t}}+
 Q(w)-\frac14\int_0^L(c_0+w(s))w(s)^2 C_2(s)\,\dd s
 +O(\sqrt t).
\end{equation}
The error is $O((1+\|w'\|_\infty^2)\sqrt t)$ uniformly over profiles with fixed sup cap, nonnegative final coupling, and fixed $N,L,c_0,\psi$. In particular the renormalized transform family with both signs of patterned quenches determines the triple density and disjoint-pair density separately.
\end{theorem}
\begin{proof}
The weak overlap identity is unchanged with the source $F_w=\sum_a g_a\mu_a$, $g_a=w(s_a)\psi|_{\Delta_a}$, and with no common prefactor $d$. Thus $M_w''=e^{tE_0}\langle F_w,e^{-tH_{c_0+w}}F_w\rangle$.

For each diagonal free pairing, the intrinsic tangential restriction and Gaussian normal factor of Section 2 are unchanged in dimension $N$. All nontangent deck translations have a nonzero minimum normal separation. Since $\|\nabla_a g_a\|_2\le C(1+\|w'\|_\infty)$ under a fixed sup cap, the sum of diagonal terms is $A(w)/(2\sqrt{\pi t})+O((1+\|w'\|_\infty^2)\sqrt t)$ by the intrinsic heat-semigroup $H^1$ estimate.

For distinct planes the common flat subtorus has dimension $N-2$. With unit normals $n_a,n_b$ of angle $\theta$, use local tangent difference coordinates along the intersection and one transverse coordinate in each plane. Their joint map to the $N$-dimensional displacement has Jacobian $|\sin\theta|$. The normal contact factors $1/\sqrt2$ from each plane give a multiplier $1/(2|\sin\theta|)$ for the intrinsic intersection volume after the normalized Gaussian integrates to one. If the pairs share a label, $|\sin\theta|=\sqrt3/2$ and the induced intersection volume is $\sqrt3$ times the coordinate triple volume. If disjoint, $|\sin\theta|=1$ and that volume is $2$ times the coordinate two-pair volume. Hence the multiplier is exactly one in either coordinate convention. The limiting integrand is $w(s_a)w(s_b)|\psi|^2$ on the relevant intersection; by symmetry and the six ordered plane choices per triple or the ordered disjoint pair choices, the sum is precisely $Q(w)$. The Gaussian first moment bounds the replacement by its trace at the intersection by $C(1+\|w'\|_\infty)\sqrt t$. A finite atlas on the flat subtori handles periodic identifications; outside a fixed intersection neighborhood the Gaussian tail is exponentially small. Additional collisions within the intersection have no effect on its volume formula and the Lipschitz trace is valid there too.

Expand the repulsive Feynman--Kac weight through one contact insertion as in Section 2. The measure now has the bounded nonnegative multiplier $c_0+w(s_a)$ on each plane. The second-insertion remainder is bounded by the same Gaussian Schur estimates, since each plane-to-plane kernel has operator norm $\le C t^{-1/2}$ for small $t$, independently of its angle. The two-insertion time simplex with three gaps has integral $O(\sqrt t)$, times bounded endpoint trace norms and bounded multipliers. This argument applies for the actual final strength, not an expansion in its magnitude.

For an all-identical-plane first insertion the constant contribution equals
\[
 -\frac{1}{4\pi}\int_0^t\frac{\dd s}{\sqrt{s(t-s)}}
 \int_{\Delta_a}(c_0+w(s_a))|g_a|^2\dd\mu_a
 =-\frac14\int_{\Delta_a}(c_0+w(s_a))|g_a|^2\dd\mu_a .
\]
Indeed the two intrinsic tangential heat profiles converge uniformly to $g_a$ with error $C(1+\|w'\|_\infty)\sqrt t$, by Lipschitz continuity and the Gaussian first moment; the bounded multiplier need not commute with the semigroup. If either outer plane differs from the middle plane, the corresponding heat profile is bounded by $C s^{-1/2}\exp[-\operatorname{dist}(\cdot,\Delta_a)^2/(Cs)]$. Its integral on the middle plane has a gain $O(\sqrt s)$ from transversality (also for disjoint pairs). The other profile is uniformly $O((t-s)^{-1/2})$. The time integral is $O(\sqrt t)$, including the reversed case. The constants depend only on fixed geometry and sup caps. Summing the identical contributions gives the indicated negative term in \eqref{eq:pattern}. Finally $e^{tE_0}$ changes the divergent term by $O(\sqrt t)$ and the rest by smaller-order terms. This proves the bound.
\end{proof}

\paragraph{Exact separation by signed patterns.}
Choose any smooth real periodic $v$; rescale it by a known positive factor $\eta$ so $\eta\|v\|_\infty<c_0$. The two quenches $w=\pm\eta v$ are both repulsive and allowed. Their mean after division by $\eta^2$ obeys
\[
 Y_v(t):=\frac{M_{\eta v}''(t)+M_{-\eta v}''(t)}{2\eta^2}
 =\frac{A(v)}{2\sqrt{\pi t}}+Q(v)-\frac{c_0 A(v)}4+O(\sqrt t).
\]
Thus its leading coefficient gives $A(v)$, and its constant gives $Q(v)$ after the known $c_0 A(v)/4$ correction; the cubic profile term cancels exactly. No independently measured pair contact is needed in the transform limit. Polarization, $[Q(v+u)-Q(v-u)]/4$, determines the symmetric measure
\[
 \dd\mathcal K(s,u)=T_3(s)\dd s\,\delta_s(\dd u)+D_{22}(s,u)\dd s\dd u.
\]
Indeed smooth product functions span a dense subspace in continuous functions on the two-torus, so the bilinear form determines a unique finite measure. Its part supported on the diagonal and its absolutely continuous part are distinct: two disjoint collision locations produce a bounded density, not a delta on $s=u$, even though four particles may coincide on a lower-dimensional subset. Therefore the full spatial triple density as well as the disjoint-pair density is identified by the patterned family. This is an identifiability statement for a family of exact work transforms, not a finite-setting reconstruction theorem for arbitrary densities.

\paragraph{Four fixed-amplitude quenches for integrated triple contact.}
For integer $\ell\ge1$ put $q=2\pi\ell/L$, $v_1(s)=\cos(qs)$ and $v_2(s)=\sin(qs)$, and use fixed $0<\eta<c_0$ independent of $q$. Define $Y_q=Y_{v_1}+Y_{v_2}$, obtained from the four actual work laws. With $J_3=\int_0^L T_3$, the identities $v_1^2+v_2^2=1$ and $\cos(qs)\cos(qu)+\sin(qs)\sin(qu)=\cos(q(s-u))$ give
\[
 Y_q(t)=\frac{I_2^{(N)}}{2\sqrt{\pi t}}+J_3-\frac{c_0I_2^{(N)}}4+
 R_q+O((1+q^2)\sqrt t),\qquad
 R_q=\iint D_{22}(s,u)\cos(q(s-u))\dd s\dd u.
\]
Here the uniform error follows from Theorem~\ref{thm:pattern}, dividing by the fixed $\eta^2$. Periodic integration by parts in $s$ of the Lipschitz density gives $|R_q|\le C/q$ (and it vanishes identically for $N=3$). For the fixed coordinate Bethe class there is also $|R_q|\le C/q^2$: with $u$ and all unspecified coordinates fixed, the restricted squared wavefunction is a continuous piecewise finite plane-wave sum as a function of $s$, with uniformly bounded first and second derivatives on each piece. Its order changes only at the finitely many fixed spectator or collision coordinates. Thus the distributional second $s$ derivative has uniformly bounded total variation (integrable derivatives plus finitely many bounded jumps of the first derivative). Integration in the unspecified coordinates preserves this total variation bound, so two periodic integrations by parts give the stronger decay. This argument requires the stated fixed coordinate Bethe regularity, not arbitrary Lipschitz initial data. If the initial state has translation-invariant contact densities, the cubic correction in each individual cosine or sine pattern already integrates to zero; two positive-sign quenches suffice there. No translation invariance is necessary for the four-quench formula.

A finite-$t$ estimator using the same four work laws at smoothing values $t$ and $4t$ is
\[
 \widehat J_3(t,q)=2Y_q(4t)-Y_q(t)
 +\frac{c_0}{4}(2\sqrt{\pi t})Y_q(t).
\]
The first combination cancels the inverse-square-root term exactly, and the second uses the leading term to correct the pair-contact contribution. Uniformly for small $t$ and $q\ge 2\pi/L$,
\[
 |\widehat J_3-J_3|\le C\big[q^{-1}+(1+q^2)\sqrt t\big].
\]
For the fixed coordinate Bethe class the $q^{-1}$ term improves to $q^{-2}$ by the preceding argument. Choose the nearest positive allowed harmonic to $t^{-1/8}$ for sufficiently small $t$, giving error $O(t^{1/4})$. With Lipschitz regularity alone the displayed estimate instead yields $O(t^{1/6})$ by $q\asymp t^{-1/6}$. These are upper bounds, not optimal rates. They quantify the cost of increasing spatial frequency simultaneously with shortening the Laplace smoothing scale; merely assuming the fixed-profile expansion uniform in unbounded $q$ would not suffice. The parameter $t$ is a mathematical work-Laplace smoothing parameter, not the physical quench duration. No arbitrary large spatial frequency at fixed apparatus bandwidth or resolution is claimed. The finite-frequency formula measures $J_3+R_q$ after the contact subtraction, so the disjoint-pair term cannot simply be dropped at finite $q$.

\section{Uniform harmonic damping and the acquisition cost of triple contact}
The preceding estimate expands the spatial patterns themselves in the
heat-kernel neighborhoods. It becomes conservative when their
frequency grows. We now retain the oscillatory factors exactly before
estimating the endpoint traces. In particular the three contact
contributions have different heat-damping rules: identical planes,
planes sharing one particle, and disjoint planes. This permits
recovery on the natural Fourier scale $q\asymp t^{-1/2}$.
The same four actual repulsive quenches suffice; we vary only the
mathematical smoothing applied to their work distributions.

Let $I_2=I_2^{(N)}=\int_0^L C_2(s)\dd s$, $J_3=\int_0^L T_3(s)\dd s$,
and $R_q$ be the disjoint-pair harmonic coefficient defined in the
preceding section. Keep the fixed amplitude $0<\eta<c_0$ in the
cosine, sine and their negative profiles, with $q=2\pi\ell/L$.
\begin{theorem}[Harmonic-resolved work transform]
\label{thm:resolved-harmonic}
For the fixed finite-particle model and initial coordinate Bethe
eigenstate of Theorem~\ref{thm:pattern}, the signed-pattern sum
obeys
\begin{align}
 Y_q(t)={}&e^{-q^2t/4}I_2
            \left(\frac{1}{2\sqrt{\pi t}}-\frac{c_0}{4}\right)
          +e^{-q^2t/2}J_3+R_q+O(\sqrt t),
 \label{eq:resolvedharmonic}
\end{align}
uniformly over \emph{all} allowed harmonics as $t\downarrow0$.
In particular, choose a fixed sufficiently small positive
constant $\chi_0$ and harmonics with $q^2t\to\chi_0$.
From the same four work laws evaluated at $t,2t,4t$, a
linear estimator of the three unknowns $I_2,J_3,R_q$ has
errors $O(t), O(\sqrt t), O(\sqrt t)$ respectively,
without an independent pair-contact calibration or a
high-frequency decay assumption on $R_q$.
The result also applies to the stated model when the
initial traces and spatial Lipschitz bounds used in its
proof are available rather than the full Bethe expansion.
\end{theorem}
\begin{proof}
The exact source pairing and Feynman--Kac expansion remain
those of Theorem~\ref{thm:pattern}. Write $f_a=\psi|_{\Delta_a}$
and let $s_a$ be the pair position coordinate on $\Delta_a$.
For each chosen pattern $v$, average the positive and
negative quenches after division by $\eta^2$. In the free term
both signs have source $v(s_a)f_a$ up to an irrelevant global
sign. In a first insertion the average of the two multipliers
$c_0+\eta v$ and $c_0-\eta v$ is exactly $c_0$; the endpoint
sources in the quadratic pairing coincide. The two-insertion
remainder bound $O(\sqrt t)$ is uniform in $q$, since only
bounded sup norms of $v$, the final strengths, and endpoint
norms enter the free contact-plane Schur estimates. The same
argument bounds by $O(\sqrt t)$ all first insertions in which
one outer plane differs from the middle one: the transverse
Gaussian localization and simplex integration depend on
the bounded endpoint sup norms, not pattern derivatives.
It remains to compute the free pairings and identical-plane
first insertion with the sum of cosine and sine profiles.

\medskip\noindent\textbf{Identical contact plane.}
For a fixed plane with intrinsic heat semigroup $P_a(t)$,
let $\xi=q\nabla_a s_a$ denote the reciprocal-lattice
frequency of $e^{iqs_a}$. In intrinsic Euclidean coordinates
$|\nabla_a s_a|^2=1/2$, because the common coordinate varies
both coincident particle positions equally. Periodic Fourier
expansion gives the exact identity
\begin{align*}
 &\langle f_a\cos(qs_a),P_a(t) f_a\cos(qs_a)\rangle
 +\langle f_a\sin(qs_a),P_a(t) f_a\sin(qs_a)\rangle\\
 &\quad=\frac12\sum_k |\widehat f_a(k)|^2
 \left[e^{-t|k+\xi|^2/2}+e^{-t|k-\xi|^2/2}\right].
\end{align*}
The pairings and Fourier normalization use the same coordinate
measure $\mu_a$. The Hessian of the Gaussian
$k\mapsto e^{-t|k|^2/2}$ has global operator norm at most $Ct$,
as is seen by differentiating twice and maximizing a polynomial
times a Gaussian. Symmetric Taylor expansion about $\xi$
and the evenness of this multiplier show that the bracket
average differs from $e^{-t|\xi|^2/2}$ by at most $Ct|k|^2$
with no restriction on $\xi$. Parseval and the fixed intrinsic
$H^1$ bound yield
\[
   e^{-q^2t/4}\|f_a\|^2_{\mu_a}+O(t),
\]
uniformly. Multiplication by the identical-plane normal
density $1/(2\sqrt{\pi t})$ gives the free diagonal term.
The exponentially small nontangent torus wrapping terms
remain uniformly small since the patterns are bounded.

In the all-identical-plane first insertion, the averaged
coupling is $c_0$ as above. The two intrinsic tangent heat
semigroups compose exactly to $P_a(t)$, and the normal
factors integrate to $1/4$ by the beta integral in Section 2.
The same Fourier estimate therefore gives
$-c_0e^{-q^2t/4}\|f_a\|^2_{\mu_a}/4+O(t)$
for this term. Periodic normal wrapping errors are
exponentially small after time integration by the same
integrable normal-kernel bounds. Sum over the identical planes.
This procedure avoids the derivative-square penalty of the
earlier fixed-profile expansion.

\medskip\noindent\textbf{Shared-label intersections.}
For two distinct planes the sum of the cosine and sine products
in the free endpoint pairing is $\cos(q(s_a(x)-s_b(y)))$.
For example let $a=12,b=13$, and set $D=x-y$ in the
torus group. Use the coordinate $s=x_1=x_2$ and the
spectator coordinates $x_4,\ldots,x_N$ in addition to the
$N$ displacement coordinates $D$. Then
$y_1=y_3=s-D_1$, $y_2=s-D_2$, $x_3=s-D_1+D_3$,
and $y_j=x_j-D_j$ for $j\ge4$.
This is an invertible integer linear change of torus coordinates
with determinant of absolute value one; equivalently substitution
between the independent coordinate labels shows it preserves
the product contact measures. Importantly
$s_a(x)-s_b(y)=D_1$ exactly modulo $L$,
so the phase is precisely a function of the displacement,
not of the shared collision position.

Replace the two traces only by their value at the intersection
with all three shared positions $s$ and the same spectator
coordinates. Since the actual trace has bounded sup norm and
is spatially Lipschitz on the torus, the absolute replacement
error is $C\sum_j\operatorname{dist}_{\mathbb T}(D_j,0)$.
The oscillatory factor has absolute value at most one and is
\emph{not} expanded. Integration against the normalized
free torus heat kernel in $D$ costs $O(\sqrt t)$ uniformly in
$q$, since the expected shortest displacement is bounded
by the first absolute moment of the corresponding unwrapped
Gaussian. Integrating the retained exact phase gives the
one-dimensional heat characteristic $e^{-q^2t/2}$:
$q$ is a genuine reciprocal-lattice wave number.
The product measure has exactly the coordinate triple
contact normalization. Every other shared-label pair follows by
permutation, so summing the ordered contributions gives
$e^{-q^2t/2}J_3+O(\sqrt t)$.

\medskip\noindent\textbf{Disjoint-pair intersections.}
For $a=12,b=34$ take instead $s=x_1=x_2$ and $u=y_3=y_4$,
with $x_j$ for $j\ge5$ and all displacement coordinates
$D$. Then $y_1=s-D_1$, $y_2=s-D_2$, $x_3=u+D_3$,
$x_4=u+D_4$ and the remaining $y_j=x_j-D_j$.
Again this torus change of variables has unit absolute
Jacobian in coordinate contact measures. Here the
phase is $\cos(q(s-u))$, independent of $D$.
Replace only the endpoint traces by their common
intersection value with pair coordinates $s,u$ and
the spectators $x_j$. The same first-moment bound
costs $O(\sqrt t)$ uniformly. Integrating the displacement
heat kernel gives exactly one, leaving $R_q$ after summing
the ordered disjoint pairs.
Thus there is no harmonic heat suppression of this coefficient
at that leading order. Combining the three cases, the first
insertion calculation and uniform remainder proves
\eqref{eq:resolvedharmonic}. The factor $e^{tE_0}$ in the
actual work-source relation adds only $O(\sqrt t)$ uniformly:
the largest leading contribution is $O(t^{-1/2})$.

\medskip\noindent\textbf{Three smoothing evaluations without an independent contact.}
Let $r=1,2,4$. Set
\[
 A_r(t)=e^{-q^2rt/4}
            \left(\frac{1}{2\sqrt{\pi r}}-\frac{c_0\sqrt t}{4}\right),
 \qquad B_r(t)=e^{-q^2rt/2}.
\]
Taking the three values of $Y_q(rt)$ yields a linear system
whose columns are $(A_r),(B_r),(1)$ and whose unknowns
are $I_2/\sqrt t,J_3,R_q$. Its error vector is $O(\sqrt t)$.
The limiting determinant at $q^2t\to\chi_0$ tends to a
nonzero value for all sufficiently small fixed $\chi_0>0$:
at $\chi=0$ the second and third columns coincide, and
the coefficient of $\chi$ in the determinant is
$-\tfrac12\det[(1/(2\sqrt{\pi r})),(r),(1)]\ne0$.
The strict convexity of $r^{-1/2}$ for positive $r$ proves
the nonzero determinant for these three distinct points.
The term with $c_0\sqrt t$ tends to zero. Thus the matrix
inverse is bounded for the fixed chosen $\chi_0$, and all
realized sufficiently small $t$ with $q$ the closest allowed
harmonic to $\sqrt{\chi_0/t}$. Multiplying back the first
unknown by $\sqrt t$ proves the three claimed error orders.
No assumption on $R_q$ was made in this inversion.
The former bound $R_q=O(q^{-2})$ also gives $O(t)$
disjoint-pair contamination on this path for the fixed
Bethe class, but it is not needed to separate the unknowns.
\end{proof}

\begin{corollary}[Achievable finite-work-sample scaling]
Keep the same initial state and four harmonic quench laws.
Suppose independent ideal work observations are drawn from
each actual discrete spectral distribution, and the work
outcomes are reported exactly. With $m$ observations per
pattern, a choice $t\asymp m^{-2/7}$ and
$q\asymp m^{1/7}$ gives a triple-contact estimator with
root-mean-square error $O(m^{-1/7})$.
In particular $O(\varepsilon^{-7})$ work observations and
harmonic order $O(\varepsilon^{-1})$ suffice for additive
error $\varepsilon$ at fixed prescribed confidence;
the total observations count all four patterns. A logarithmic
factor in inverse failure probability suffices for higher
confidence by repeating independent batches and taking
the median. This is an achievable statistical upper bound,
not a minimax lower bound.
\end{corollary}
\begin{proof}
For each of the four quenches, with true work random
variable $W\ge-E_0$, evaluate $W^2e^{-rtW}$ on the
same sample at all three smoothing times. Its expectation
is exactly $M''_w(rt)$. Repulsiveness, free heat domination
and the contact-plane Schur bound in Section 2 imply
$M''_w(rt)\le C t^{-1/2}$, uniformly for these bounded
profiles including growing $q$, since
$M''_w(rt)=e^{rtE_0}\langle F_w,e^{-rtH}F_w\rangle$
and the absolute-value endpoint pairing is bounded by
the free kernel with bounded trace norms. This does
not assume that the unsmoothed work variance is finite.

For $r=1,2,4$, $W\ge-E_0$ gives
$\sup W^2e^{-rtW}\le C t^{-2}$ at small $t$:
positive $W$ has a finite maximum of this order, and the
bounded negative interval gives only a fixed constant.
Consequently
\[
 \operatorname{Var}(W^2e^{-rtW})
   \le \mathbb E[(W^2e^{-rtW})^2]
   \le Ct^{-2} M''_w(rt)\le Ct^{-5/2}.
\]
The finite linear combinations defining signed $Y_q$ and
the bounded inverse in the theorem have bounded coefficients
(the amplitude $\eta$ is fixed). By Cauchy--Schwarz for
covariances, using the same work draws at different smoothing
parameters does not alter the upper variance order
$C m^{-1}t^{-5/2}$ of the triple-contact estimator.
Its squared deterministic bias is $O(t)$. Balancing these
two errors proves the displayed root-mean-square order.
Chebyshev's inequality, followed if desired by independent
median batches with fixed individual success probability
above one half, proves the confidence statement.
The constants are uniform in any initial class with a
common bound for the fixed-state quantities used in the
theorem (including energy and trace Lipschitz and norm
bounds). The growth of harmonic order is a spatial control
resource and is explicitly counted separately; no fixed
bandwidth limit, finite quench duration, finite-resolution
work instrument, or arbitrary unknown-state lower bound
is asserted.
\end{proof}

\section{Matched harmonic extrapolation and sample cost}
The $O(\sqrt t)$ remainder in (14) does not by itself justify
extrapolation, because it includes contributions from intersections,
tangential trace cusps, and additional contact insertions. We show
that their order-$\sqrt t$ coefficient is stable when the smoothing
time is divided by four and the actual reciprocal-lattice harmonic
is doubled. This uses the piecewise finite-wave Bethe class, not just
a Lipschitz trace. The procedure improves acquisition cost without
requiring a new unknown-state minimax assumption.

\begin{theorem}[Matched harmonic expansion and bias cancellation]
In the fixed finite-particle coordinate Bethe model of Theorem 4,
fix a sufficiently small $\chi>0$. Take integer harmonics
$q=2\pi\ell/L$ and $t=\chi/q^2$, with $\ell\to\infty$. For each
$r=1,2$ there exists a finite real $C_r(\chi)$ depending on the actual
initial state and fixed constants, but not on $q$, such that
\begin{equation}
 Y_q(rt)=e^{-r\chi/4}I_2
 \left(\frac{1}{2\sqrt{\pi rt}}-\frac{c_0}{4}\right)
 +e^{-r\chi/2}J_3+\sqrt t\, C_r(\chi)+O(t).
 \tag{15}
\end{equation}
There exists a linear estimator using the four signed harmonic
quench laws at each of $q,2q$ (eight laws in total) with deterministic
bias $O(t)$, no independent pair-contact calibration and no knowledge
of $C_r$. With $m$ independent ideal work draws per law, harmonics
$q\asymp m^{1/9}$ achieve root-mean-square error $O(m^{-2/9})$.
Thus at fixed confidence additive error $\epsilon$ is attainable
with $O(\epsilon^{-9/2})$ total draws and harmonic order
$O(\epsilon^{-1/2})$. These are upper bounds, not a minimax optimality
claim.
\end{theorem}

\begin{proof}
We use throughout the coordinate contact measures and actual
repulsive Feynman--Kac kernel of Theorems 3--4. The initial
coordinate Bethe eigenfunction or a finite same-energy combination
is continuous and piecewise a finite smooth wave sum on the chambers
cut by collision planes. All derivatives through order two on
closed pieces are bounded. The same is true of its restrictions
to contact planes or their intersections, after partition into
the induced chambers. Constants in the proof may depend on these
bounds and the fixed particle number. There is no bound on a
derivative of the quench pattern: its oscillatory factors are
retained.

\paragraph{Free identical-plane term.}
Let $f_a$ be the actual intrinsic trace on plane $a$, with Fourier
coefficients in the normalization of (14); the plane is a fixed
flat subtorus. The gradient is piecewise Lipschitz and bounded,
with finitely many flat interfaces. For small tangential translation
$h$, away from the interfaces the squared gradient difference is
$O(|h|^2)$, and in their $O(|h|)$ neighborhoods it is bounded.
Consequently $\|\nabla f_a(\cdot+h)-\nabla f_a\|_2^2\le C|h|$.
Average Parseval over a ball $|h|\le1/R$ in the tangent space:
the average factor $|e^{ik\cdot h}-1|^2$ is bounded below by a
positive constant for $|k|\ge R$ (continuity and decay of the
Fourier transform of the unit ball). Hence
\[
 \sum_{|k|>R}|k|^2|\widehat f_a(k)|^2\le C/R,qquad
 \sum_{|k|\le R}|k|^4|\widehat f_a(k)|^2\le C(1+R),
 \quad R\ge1 .
\]
The second estimate is dyadic summation of the first. Put
$g(x)=e^{-|x|^2/2}$ and $\xi=q\nabla_a s_a$. In the exact
symmetric Fourier formula of Theorem 4, expand
$[g(\sqrt{rt}\,\xi+\sqrt{rt}\,k)+
g(\sqrt{rt}\,\xi-\sqrt{rt}\,k)]/2$ to second order.
For $|k|\le t^{-1/2}$ the remainder is at most $Ct^2|k|^4$ by
bounded fourth derivatives; outside, use $C(1+t|k|^2)$.
The two tail estimates give summed error $O(t^{3/2})$.
Thus the tangential pairing is its old leading term plus
\[
 \frac{rt}{2}\sum_k |\widehat f_a(k)|^2
 k^T (\nabla^2g)(\sqrt{r\chi}\,\nabla_a s_a)k
 +O(t^{3/2}).
\]
The coefficient is finite and independent of $q$. The normal
factor $(2\sqrt{\pi rt})^{-1}$ then gives a fixed $\sqrt t$
coefficient and $O(t)$ remainder.

\paragraph{Free crossings: directional cusp instead of a Lipschitz error.}
For distinct endpoint planes use exactly the integer coordinate
substitutions in Theorem 4, with the shared coincidence(s)
and unchanged spectator coordinates denoted collectively by $z$,
and the displacement by $D$. In the unwrapped Gaussian part,
the endpoint product admits an integrated expansion
\[
 \overline{f_a(x)} f_b(y)=|\psi(z)|^2+\mathcal L_{ab}(z;D)
 +\text{remainder}.
 \tag{16}
\]
Here $\mathcal L_{ab}$ is bounded by $C|D|$, piecewise linear
and positively homogeneous in $D$; it is the directional
first-order Taylor term on the appropriate collision chambers
of the two endpoints. Precisely, for each base $z$ outside the
$C|D|$ neighborhood of additional collisions not identically
satisfied on this intersection, the chamber of each displaced
endpoint is determined by the signs of the linear displacements
in the identically satisfied collisions and by the strict base
inequalities in the others. Taylor along these segments in the
closed chambers gives error $O(|D|^2)$. On the exceptional base
neighborhood the Lipschitz estimate and the bound on
$\mathcal L_{ab}$ give error $O(|D|)$; its coordinate measure is
$O(|D|)$ by the finite collection of nontrivial affine
collision hyperplanes. This also covers a base where spectators
meet either marked collision. Thus the base-integrated
absolute error is $O(|D|^2)$, including at the triple cusp.
Gaussian integration costs $O(t)$; the distant periodic
displacements are exponentially small.

For shared-label planes the exact harmonic phase is
$\cos(qD_j)$ for the common label $j$. Under $D=\sqrt{rt}\,d$
it is independent of $t$ on the prescribed path, and (16)
gives the leading shared-label term of (14) plus a fixed
$\sqrt t$ coefficient. For disjoint pairs the phase is
$\cos(q(s-u))$, independent of displacement. The leading
disjoint-pair coefficient is already $O(q^{-2})=O(t)$ by
the piecewise-Bethe derivative bound of Section 4.
The coefficient of the first-order term also has variation
bounded independently of $q$ after integration in the
spectator coordinates and the scaled Gaussian variables:
at fixed $d$ and the other coordinates, the first derivatives
on the finite base chambers are bounded piecewise Lipschitz
functions of $s$ with finitely many bounded jumps, with
bounds $C|d|$. Integrating this variation costs only a
Gaussian first moment. Periodic integration by parts once
therefore bounds the disjoint first-order harmonic coefficient
by $C/q$. Multiplying by $\sqrt t$ makes this $O(t)$. The
same estimates apply to complex traces by taking real parts
of the summed symmetric pairing, and do not presume
translation invariance.

\paragraph{One and two contact insertions.}
Expand the Feynman--Kac weight to second order in the occupation
local time. For $x\ge0$ the absolute third-order error is
at most $x^3/6$. Mollifying each contact plane and using
the identical Schur and dominated-convergence argument of
Section 2 gives a remainder from three contact insertions
bounded by the four-gap simplex integral
$C\int_{s_1+\cdots+s_4=rt}\prod s_i^{-1/2}\,ds_1ds_2ds_3=O(t)$.
All endpoints and profile multipliers are bounded independently
of the harmonic; the expansion is in time, not coupling.

For one insertion the average of the two signed strengths is
exactly $c_0$. All-identical planes contribute their old leading
constant, with $O(t)$ error by the tangential Fourier estimate
above and the exact normal beta integral. For other triples of
planes let $d_\perp$ be the rank of their normals. It is two
or three. Rank three requires both outer planes different
from the middle and their normals projected onto the middle
plane linearly independent. Integrating the two outer Gaussian
profiles leaves the two independent transverse exponentials
on the middle plane. Their spatial integrals give gains
$\sqrt{s_1}$ and $\sqrt{s_2}$ in their respective directions,
cancelling both normal $s_i^{-1/2}$ factors; the subsequent
time integral is $O(t)$. This uses only Gaussian bounds and
bounded endpoint traces.

For rank two, localize all three endpoints to a tube of their
common intersection $H$; at least one adjacent pair is
distinct. The middle point's distance to $H$ is bounded by a
constant times the displacement to that distinct outer plane.
The other endpoint is within the sum of the two displacements
from the middle one. Choose a base on $H$ and linear tangent
and normal difference coordinates; their constant Jacobian
comes from the flat coordinate contact measures. The
intersection has dimension $N-2$, the three planes have
$3(N-1)$ integration coordinates, leaving $2N-1$ difference
coordinates. Rescale these by $\sqrt{rt}$ and the time gaps by
$rt$. The two normalized Gaussian factors and one time integral
leave net factor $(rt)^{1/2}$, since
$(2N-1)/2-N+1=1/2$. Replace the endpoint traces by their common
base value. This incurs an extra $O(\sqrt t)$, in the integrated
rank-two estimate: any displacement times its Gaussian is
bounded by $C\sqrt t$ times a Gaussian with doubled variance,
and the same transversality integration gives $O(\sqrt t)$
for the original time integral even at a vanishing time
fraction. Thus the total trace-replacement error is $O(t)$.
This argument also justifies absolute integrability of the
rescaled coefficient over the whole time-fraction simplex
by the same uniform one-insertion bound. Local coordinate
lifts can be chosen with a fixed tube radius: outside the
tube some displacement has fixed positive size, giving
$e^{-c/t}$ times the integrable broader Gaussian bound.
The flat intersection is integrated exactly over its compact
coordinate volume (all charts combined); no truncated
Gaussian volume remains in the coefficient.

If the endpoint pair positions coincide on $H$, the phase is
a linear displacement phase at scale $q\sqrt{rt}=\sqrt{r\chi}$,
so the resulting coefficient is independent of $q$.
If they remain distinct (the two disjoint-pair locations),
the phase additionally contains $q(s-u)$. The base amplitude
is then $|\psi(z)|^2$ times a constant geometry factor,
with bounded first variation in $s$ for fixed other
coordinates. Its integral is $O(1/q)$ by periodic integration
by parts; the rescaled Gaussian factor depends on $\chi$ and
not on the base, so this term is $O(t)$.

For two insertions with any distinct planes in the sequence of
four, choose an adjacent distinct pair. Integrate the other
two kernels outward with the bounded multiplier and trace
Schur sup-integral estimates; the selected pair has bounded
double surface integral by transversality, gaining a factor
$\sqrt{s_i}\le\sqrt{rt}$ over its normal bound.
The three-gap simplex baseline is $O(\sqrt t)$, hence this
contribution is $O(t)$. If all four planes agree, the three
normal factors contribute $(rt)^{1/2}$ after integrating in the
two time gaps. The three tangential increments are ordinary
Gaussian increments on the intrinsic flat subtorus; replacing
the endpoint traces by their base value costs an additional
$O(\sqrt t)$ by the same first-moment bound. The sign average
of two profile multipliers is
$c_0^2+\eta^2 v(s_1)v(s_2)$, multiplied by the endpoint factors
$v(s_0)v(s_3)$, and summed for the cosine and sine experiments.
Expand the finite trigonometric products into exponentials:
each phase is $j q s$ on the common base plane, plus a
linear phase in the scaled increments with coefficients
$q\sqrt{rt}=\sqrt{r\chi}$. Terms with $j=0$ give a
fixed finite coefficient; those with nonzero integer $j$
cost $O(1/q)$ after integrating $|f_a|^2$ in the base
collision coordinate by its Lipschitz regularity.
The remaining simplex coefficient is finite by the three
normal factors. This proves the required $\sqrt t$ expansion
with $O(t)$ error also for two insertions.

The preceding estimates hold for each fixed $r$ and
$\chi>0$. Finally $e^{rtE_0}$ in the exact source identity
adds a fixed order-$\sqrt t$ term from the leading
inverse-square-root singularity; its effects on constant
and smaller terms are $O(t)$. Combining the terms proves
(15).

\paragraph{Estimator and trial count.}
At each scale define $\widehat J_q(t)$ by the two-by-two
linear inverse on $Y_q(t),Y_q(2t)$ with columns
$e^{-r\chi/4}(1/(2\sqrt{\pi r})-c_0\sqrt t/4)$
and $e^{-r\chi/2}$, $r=1,2$, unknowns
$I_2/\sqrt t,J_3$. At $\chi=0,t=0$ the columns
are independent, and so are they for all sufficiently
small fixed $\chi>0,t>0$. The weights producing $J_3$
are bounded and converge with $O(\sqrt t)$ error to
weights depending only on $\chi$. Consequently
$\widehat J_q(t)=J_3+\sqrt t C(\chi)+O(t)$.
The matched harmonic $2q$ at $t/4$ has exactly the same
$\chi$ and the same coefficient, and
\[
 \widehat J_{\mathrm{rich}}=2\widehat J_{2q}(t/4)
                          -\widehat J_q(t)=J_3+O(t).
\]
This estimator uses two different actual controlled quenches
per signed pattern, not repeated estimates at one fixed
spatial frequency or an independent contact observation.
The variance bound of Corollary 1 holds uniformly for
both sets of patterns and both times (the factor of four
in the smaller time changes only a constant).
The bounded linear weights thus give variance
$O(m^{-1}t^{-5/2})$. Balancing squared bias $O(t^2)$
against this bound gives $t\asymp m^{-2/9}$ and
$q\asymp m^{1/9}$, with nearest integer harmonic chosen first
and $t=\chi/q^2$ exactly. The fixed confidence and median
amplification argument from Corollary 1 gives the stated
costs. A fixed but arbitrary initial state is covered,
or a class with uniform stated piecewise derivative bounds
and energies; no information-theoretic lower bound over
physical Bethe data is implied.
\end{proof}

\section{Scope}
The raw spectral-atom obstruction proved here remains specific to three particles and the homogeneous ground-state quench. The patterned-transform theorem covers any fixed finite particle number with positive initial strength and coordinate-Bethe eigenstate data. It separates triple and disjoint-pair coincidences; no extension of the raw-tail obstruction to arbitrary patterned quenches is implied. The protocol requires access to a smoothed work transform with controlled subtraction; no claim is made about apparatus errors, a thermodynamic limit, or finite-range regularization. The exact triple contact observable and the obstruction to an ordinary subleading tail are logically different from the leading pair-contact result. They delimit which information the work law offers and in what form.

\section*{AI usage declaration}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.

\end{document}